\documentclass[11pt,a4paper]{amsart}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\definecolor{Ink}{HTML}{1B3143}
\definecolor{Ocean}{HTML}{00686A}
\definecolor{Rust}{HTML}{A0401C}
\usepackage[colorlinks=true,linkcolor=blue!60!black,
  citecolor=green!40!black,urlcolor=blue!60!black]{hyperref}
\usepackage{microtype}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf{1}}
\newcommand{\var}{\operatorname{Var}}
\newcommand{\Exp}{\operatorname{Exp}}
\newcommand{\Pois}{\operatorname{Pois}}
\newcommand{\diff}{\mathbin{\triangle}}
\newcommand{\Rwd}{\mathcal R}
\newcommand{\Cstar}{C_{\mathrm{bip}}}
\newcommand{\PaperTitle}{Same local limit, different costs of changing a maximum-weight independent set}
\title[Same local limit, different costs of change]{Same local limit, different costs of changing\\ a maximum-weight independent set}
\author{Jack Kenter}
\address{Independent Researcher}
\email{jackkenter.research@gmail.com}
\urladdr{https://orcid.org/0009-0006-9524-3903}
\date{January 1, 2027. Version 1. Preprint. Not peer reviewed.}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={Jack Kenter},
  pdfsubject={Local limits and near-optimal independent sets in two-group random graphs.},
  pdfkeywords={independent sets, random graphs, near-optimal solutions, local weak convergence}}
\begin{document}
\begin{abstract}
Two random graphs look the same around a typical vertex, even when
we display the vertex weights and mark the maximum-weight independent
set. Can the cost of changing that set have a different order in the
two graphs? Yes. Take independent mean-one exponential weights and
mean degree tending to $2e$. Changing at least a fraction $d$ of all
membership decisions costs order $d^{5/2}$ per vertex in the ordinary
random graph, but only $(e^3/48+o(1))d^4$ in the balanced bipartite
graph. To interpolate, give each pair an edge independently with
probability $2ea/n$ within groups and $2e(2-a)/n$ between groups.
For every $0\le a\le1$ the marked local limit is the same once group
labels are hidden. The least loss has order $\min\{d^{5/2},d^4+ad^2\}$
with uniform constants. Away from $a\asymp\sqrt d$, we determine
whether every near-minimizer must substantially reduce membership
in one group. The results hold with
high probability as $n$ tends to infinity first, then $d$ to zero.
\end{abstract}
\maketitle

\section{What a neighborhood cannot tell us}\label{sec:intro}

A fund chooses the most valuable collection of projects it can
undertake. Some pairs of projects conflict, so it cannot take both.
Suppose we see a typical project, its neighbors out to any fixed
distance, their values and even the fund's original choices. Can
these observations tell us how much the fund must give up to
change a prescribed fraction of its decisions?

A small example shows what the observations miss. In
Figure~\ref{fig:four} the fund takes projects worth 5 and 3.
Switching to the other two costs 2 and changes four decisions.
If the two divisions alternate along the path, \emph{both} places
pass from one division to the other. If each division occupies
half the path, neither loses a place.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
 \foreach \i/\lab/\lb/\lc/\desc in
 {0/Alternating/$R$/$L$/{Two places change divisions},
  1/Consecutive/$L$/$R$/{One place per division throughout}}{
  \begin{scope}[xshift=\i*7cm]
  \node at (2.1,.78){\lab};
  \draw[Ink,thick] (0,0)--(4.2,0);
  \foreach \x/\v/\g in {0/5/$L$,2.8/3/\lc}
    {\node[circle,draw=Ink,fill=Ink,text=white,minimum size=6mm] at (\x,0){\v};
     \node at (\x,-.58){\g};}
  \foreach \x/\v/\g in {1.4/4/\lb,4.2/2/$R$}
    {\node[circle,draw=Ink,fill=white,minimum size=6mm] at (\x,0){\v};
     \node at (\x,-.58){\g};}
  \node at (2.1,-1.11){\desc};
  \end{scope}
 }
\end{tikzpicture}
\caption{The same switch from filled to open vertices. Hide the
division labels $L,R$ and the pictures coincide. Relabeling alone
does not change the cost. In our random graphs the divisions
determine where conflicts can occur.}\label{fig:four}
\end{figure}

In a large network, the opportunity to shift work between groups
can change the \emph{order} of the loss. We vary the distribution
of conflicts between and within groups while holding the limiting
average degree fixed. The local observations have the same limiting
law throughout, yet even the most economical way to change decisions
switches from one strategy to another.

\subsection{Model and results}
A vertex is a project and an edge is a conflict. An independent set
contains no edge. Divide an even number $n>4e$ of vertices into two
equal groups $L,R$, where $e=\exp(1)$. For $0\le a\le1$ put an edge
on each unordered pair independently with probability
\begin{equation}\label{eq:model}
 p_{\rm in}=\frac{2ea}{n}\quad\text{within groups},\qquad
 p_{\rm out}=\frac{2e(2-a)}{n}\quad\text{between groups}.
\end{equation}
The expected degree tends to $2e$ for all $a$. Thus $a$ controls
\emph{where} the conflicts fall. At $a=0$ the graph is bipartite;
at $a=1$ it is the ordinary random graph $G(n,2e/n)$.

Independently of the graph, draw independent weights $w_i\sim\Exp(1)$.
Write $W(I)=\sum_{i\in I}w_i$ and let $A$ be the heaviest independent
set. Almost surely all subset sums are distinct. For a competing
independent set $I$, put
\[
 Q(I)=\frac{|I\diff A|}{n},\qquad
 \ell(I)=\frac{W(A)-W(I)}{n},\qquad
 F_n(d,a)=\min_{Q(I)\ge d}\ell(I).
\]
Here $\diff$ is symmetric difference. The minimum is over a single
set chosen after observing the graph and weights; an empty minimum is
$+\infty$. The quota is at least $\lceil nd\rceil$ membership changes.
There is no requirement that $|I|=|A|$. Both axes use \emph{all}
vertices as denominator.

\begin{theorem}[Cost of change]\label{thm:cost}
There are absolute $c,C,d_0>0$ such that for every fixed
$0<d<d_0$ and $a\in[0,1]$,
\begin{equation}\label{eq:main}
 \Pr\{c B(d,a)\le F_n(d,a)\le C B(d,a)\}\longrightarrow1,
 \qquad B(d,a)=\min\{d^{5/2},\,d^4+ad^2\}.
\end{equation}
At $a=1$ the same bounds hold through all graph sizes, including odd $n$.
\end{theorem}

\emph{With high probability} refers to $n\to\infty$ at fixed parameters.
We may choose $a=a(d)$ before this limit. The constants are uniform;
we claim neither a common event over $a$ nor a rate for $d=d(n)$.
We write $\asymp$ for two-sided bounds up to constant factors.
Constants are absolute unless indicated otherwise.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small}]
 \fill[Ocean!9] (0,0) rectangle (3.8,1.05);
 \fill[Ink!4] (3.8,0) rectangle (8.65,1.05);
 \fill[Rust!9] (8.65,0) rectangle (13.25,1.05);
 \draw[Ink,thick] (0,0)--(13.25,0);
 \foreach \x/\v in {0/0,3.8/d^2,8.65/\sqrt d,13.25/1}{
   \draw[Ink] (\x,-.1)--(\x,1.05); \node[below] at (\x,-.11){$\v$};}
 \node at (1.9,.53){$d^4$}; \node at (6.22,.53){$ad^2$};
 \node at (10.95,.53){$d^{5/2}$};
 \node[anchor=west,text=Ink] at (0,1.46){Loss per vertex, up to constant factors};
 \draw[-{Latex},Ink] (3,-.97)--(10.3,-.97)
 node[midway,fill=white,inner xsep=7pt]{More within-group conflicts ($a$)};
\end{tikzpicture}
\caption{Read from left to right at small fixed $d$. The first scale
marks a change in the cost of favoring one group. At the second,
changes with little net decline in either group become competitive.
Spacing is schematic.}\label{fig:regimes}
\end{figure}

For instance, $a=d$ gives order $d^3$, while \emph{every fixed}
$a>0$ eventually gives order $d^{5/2}$. Figure~\ref{fig:regimes}
shows why knowing both endpoints would not give the intermediate law.

For $g=L,R$, define the signed decline and the total deficit by
\[
 D_g(I)=\frac{|A\cap g|-|I\cap g|}{n},\qquad
 E(I)=(D_L(I))_++(D_R(I))_+,\qquad x_+=\max(x,0).
\]
A group that drops 10 projects and adds 9 contributes $1/n$ to $E$,
but $19/n$ to $Q$. Growth in the other group does not erase this deficit.

\begin{theorem}[Which changes are cheap]\label{thm:shape}
There is an absolute $c_0>0$. For every $M\ge1$ there are
$\epsilon_M,d_M,C_M>0$ such that for each fixed $0<d<d_M$ and
$a\in[0,1]$, with high probability \emph{all} independent sets with
$Q(I)\ge d$ and $\ell(I)\le M F_n(d,a)$ satisfy
\begin{enumerate}
\item $E(I)\ge c_0d$ if $a\le\epsilon_M\sqrt d$;
\item $E(I)\le C_M d^{5/4}/\sqrt a$ if $a>0$.
\end{enumerate}
The second bound is $o(d)$ when $a/\sqrt d\to\infty$ as $d\downarrow0$
after the large-graph limit.
\end{theorem}

This comparison concerns net losses, not equality of group sizes.
At the bipartite endpoint we can say more. A right-to-left change
removes a vertex on the right or adds one on the left. The reverse
direction accounts for the remaining changes.

\begin{theorem}[Bipartite coefficient]\label{thm:sharp}
Set $\Cstar=e^3/48$. For every $\epsilon>0$ and all sufficiently
small fixed $d>0$,
\[
 \Pr\left\{\left|F_n(d,0)/d^4-\Cstar\right|>\epsilon\right\}\to0 .
\]
The same holds if only one prescribed direction is allowed.
More precisely, for each fixed $H,\eta>0$ and every sufficiently
small fixed $d>0$, with high probability no set losing at most
$Hd^4$ per vertex makes at least $\eta dn$ changes in \emph{each}
direction.
\end{theorem}

\begin{proposition}[What a neighborhood reveals]\label{prop:local}
At every fixed radius, the neighborhood of a uniform vertex has the
same limiting law for every $a$ after erasing group labels. This
remains true with both the weights and the indicators of membership
in $A$ displayed at every vertex in the neighborhood.
\end{proposition}

Thus even these marked neighborhoods do not determine the power of
$d$ in the price of a change. They describe the original choices
accurately but need not tell us which alternatives can coexist.

\subsection{Relation to earlier work}
Aldous and Percus~\cite{AP} asked how excess cost scales with distance
from an optimum. Penalizing overlap is also central to the coupled
optimization in Pagnani, Parisi and Rati\'eville~\cite{PPR}.
Aldous, Bordenave and Lelarge~\cite[Theorem 2]{ABL} impose a lower
bound on symmetric difference and prove quadratic order for a limiting
expected loss on a line with random penalties. For the related
question in random assignment, D'Ambrosio~\cite{DA} and I~\cite{JK}
independently proved cubic laws in different limiting regimes.
There the number of matches is fixed. Here penalizing retained
vertices alone would miss additions.

Gamarnik, Nowicki and \'Swirszcz~\cite[Theorem 3(2), Sec.~5.2]{GNS}
identify the exponential-weight recursion and its uniqueness threshold
$2e$ for the ordinary random graph. This is our choice of mean degree.
For unweighted vertex cover Suzuki and Kabashima~\cite[eqs.~(22),
(33)--(34)]{SK} study a two-group recursion and its stability.
Their unperturbed equation coincides with ours on halving the mean
degrees and rescaling the messages; see Section~\ref{sec:local}.
The question here is the loss after a prescribed number of decisions
change, rather than the stability of an algorithm.

A companion paper~\cite{NC} varies the mean degree of the homogeneous
graph. It gives the $d^{5/2}$ endpoint at degree $2e$ and an upper
bound that we use for every $a$. We also use its tree-size law
\cite[Lemma~3.1]{NC} in the lower bound. Here we keep the degree fixed.
We need a different lower bound when within-group edges become
rare, and a second construction to exploit their scarcity. The
bipartite coefficient does not use the companion paper.

The distinction between local and global information on graphs
is classical; compare the regular and bipartite examples in
Hatami, Lov\'asz and Szegedy~\cite[Sec.~10]{HLS}. Our comparison holds
for the same weighted optimization rule and the same local law
\emph{including the original choices}. It separates the small-distance
costs of alternative choices. For independent rather than exactly balanced group labels
and $a>1-1/\sqrt{2e}$ in our notation, Mossel, Neeman and Sly~\cite[Theorem 2.4]{MNS}
transfer high-probability events about the unlabelled graph to and
from the ordinary model. That comparison neither reaches the
bipartite endpoint nor controls the labelled deficits here.

\section{Two ways to pay for a change}\label{sec:strategy}

Suppose a rival changes $dn$ decisions. Either at least one group
loses many members on balance, or the rival makes many changes without
much net loss in either group. We give a lower bound in each case and
construct a set at each of the two prices. The constructions need not
be optimal. Crucially, neither takes a mixture of two solutions to
meet the quota.

\subsection{Net departures}
Reduce every weight in $R$ by $u>0$, and write $I_u$ for the new
optimum. Its gain over $A$, measured with the reduced weights and
divided by $n$, is $uD_R(I_u)-\ell(I_u)$. Comparing with $A$ and
with an arbitrary independent set $I$ gives
\begin{equation}\label{eq:fieldtest}
 0\le\ell(I_u)\le uD_R(I_u),\qquad
 uD_R(I)-\ell(I)\le uD_R(I_u).
\end{equation}
The same test is available on the left. The function that turns the
price $u$ into a decline in membership is simple up to constants.

\begin{proposition}[Group response]\label{prop:field}
Let $z=z_a(u)>0$ solve $az+z^3=u$. For sufficiently small fixed
$u>0$, with high probability $c z\le D_R(I_u)\le C z$.
\end{proposition}

We prove this in Section~\ref{sec:local}. In particular, on the event
of both group tests, \emph{every} competitor satisfies
\begin{equation}\label{eq:allD}
 E(I)\le 2\ell(I)/u+2C z_a(u).
\end{equation}
The two terms $az$ and $z^3$ are comparable at $a=z^2$.
To induce a decline of order $d$ we therefore pay order $ad+d^3$
per departure, or $ad^2+d^4$ per vertex.

\subsection{Many changes, small deficits}
If each group replaces its departures, the preceding test may see
nothing. Instead pay a reward $s$ for each changed decision, with
a deduction for net departures. This gives a bound on every rival.

\begin{proposition}[Collective changes]\label{prop:collective}
There exist absolute $K_0,C>0$ such that for every sufficiently
small fixed $s>0$, with high probability, all independent sets of
the original graph satisfy
\begin{equation}\label{eq:collective}
 \ell(I)\ge s\big(Q(I)-K_0 E(I)\big)-C s^{5/3}.
\end{equation}
\end{proposition}

Why deduct for departures? To price a conflict across the groups
we need new members on \emph{both} sides. Without the deduction,
a rival could leave one group almost entirely in favor of the other.
We can afford the deduction because \eqref{eq:allD} already controls
net departures.

\begin{proof}[Proof of Theorems~\ref{thm:cost} and~\ref{thm:shape}
given the two propositions]
Put $r=ad+d^3$. For $T\ge1$,
$T^{1/3}d\le z_a(Tr)\le Td$ by substitution. Choose a large absolute
$T$. Proposition~\ref{prop:field} and \eqref{eq:fieldtest} give a
single set $I_{Tr}$ with $Q\ge D_R>d$ and $\ell=O(dr)$.

For the other upper bound observe that the probabilities
in \eqref{eq:model} are at most $4e/n$, and each row sums to
\[
 (n/2-1)p_{\rm in}+(n/2)p_{\rm out}=2e-2ea/n.
\]
Thus \cite[Theorem~1.2]{NC} applies with $D=4e$ and $c_n=2e$,
uniformly in $a$. Its upper bound gives a single independent set
with $Q\ge d$ and $\ell=O(d^{5/2})$, with exactly the denominator
and integer quota used here. At $a=1$ both bounds for odd $n$
follow from \cite[Theorem~1.1]{NC} at $\varepsilon=0$.
The general lower bound of \cite{NC} would require a positive
constant $\kappa$ with at least $\kappa|U|^2/n-o(n)$ expected
edges in every vertex set $U$. Taking $U=L$ forces $\kappa\le ea$,
so this cannot give a uniform lower bound as $a$ tends to zero.

For the lower bound take $s=\epsilon d^{3/2}$ in \eqref{eq:collective},
where $C\epsilon^{2/3}\le1/4$. For $Q\ge d$ this gives the dichotomy
\begin{equation}\label{eq:fork}
 \ell\ge \epsilon d^{5/2}/4
 \quad\text{or}\quad E\ge d/(2K_0).
\end{equation}
In the second case use $u=\alpha r$, where $0<\alpha<1$ is so small
that $2C\alpha^{1/3}\le1/(4K_0)$ in \eqref{eq:allD}.
Since $z_a(\alpha r)\le\alpha^{1/3}d$, we obtain
$\ell\ge \alpha rd/(8K_0)$. This proves \eqref{eq:main}.

The first upper bound gives
$M F_n(d,a)\le CM d^{5/2}(a/\sqrt d+d^{3/2})$.
Choose $\epsilon_M,d_M$ small enough that
$CM(\epsilon_M+d_M^{3/2})<\epsilon/4$. If $a\le\epsilon_M\sqrt d$
and $d<d_M$, the first option in \eqref{eq:fork} is impossible
for the stated rivals, so take $c_0=1/(2K_0)$.
For every $a>0$ use $u=\sqrt{a d^{5/2}}$ in \eqref{eq:allD}.
The inequalities $z_a(u)\le u/a$ and $\ell\le M F_n(d,a)\le C_M d^{5/2}$
give the asserted bound. All tests use only finitely many fixed
prices at each $d,a$ and apply irrespective of how the rival was chosen.
\end{proof}

\subsection{Where the powers come from}
Sections~\ref{sec:counts}--\ref{sec:edges} prove
Proposition~\ref{prop:collective}. The key is to count new members
on both sides \emph{on the same graph} and exclude those that can
be dropped cheaply. Section~\ref{sec:counts} varies four rewards
(a vector $\lambda$) and restores cross edges with probability $t$.
For almost every $\lambda$ and then almost every $t$, when the
limiting changed fraction $q$ exceeds a large multiple of $s^{2/3}$,
we find in expectation at least $c q^2n^2$ absent pairs whose
insertion costs at least $s^{1/3}$ each. A pair occurs with
probability of order $1/n$. Balancing the resulting charge per
vertex $s^{1/3}q^2$ against the reward $sq$ suggests $q$ of order
$s^{2/3}$, hence profit of order $s^{5/3}$.

Sections~\ref{sec:direction} and~\ref{sec:mix} prove
Theorem~\ref{thm:sharp}. They use the local argument of
Section~\ref{sec:local} but do not require the collective bound.

\section{What a local calculation can price}\label{sec:local}

We first change weights on one side only. This calculation needs
the limiting number of selected vertices on each side, not the
joint law of two optima. The distinction matters: subtracting two
counts gives net departures, not the number of changed decisions.

\subsection{Local tests valid for every exterior}\label{sec:cert}
Use groups of sizes $\lfloor n/2\rfloor,\lceil n/2\rceil$ so that
the proof also covers odd $n$ at $a=1$. In intermediate arguments
allow fixed integer offsets $j_L,j_R$ to these sizes. The total is
$m=n+j_L+j_R$. Normalize counts and losses by $m$ on such a graph
but retain $n$ in every edge probability. Write
\[
 K=\begin{pmatrix}a/2&1-a/2\\1-a/2&a/2\end{pmatrix}.
\]
The probability for a pair of types $i,j$ is $4eK_{ij}/n$.

For fixed radius the ball about a uniform vertex of type $i$ tends
to a tree with independent $\Pois(2eK_{ij})$ numbers of children
of type $j$ at each type-$i$ vertex, and independent original weights.
Two distinct uniform roots of specified types give independent limits.
Indeed, stop the exploration after $B$ vertices. The fresh counts
have $n/2+O(B+1)$ binomial trials for fixed offsets, and extra edges
and collisions cost $O_B(1/n)$. The cap can be removed: each new
offspring count is dominated by $\operatorname{Bin}(m,4e/n)$, whose
moments of any fixed order are bounded uniformly for large $n$.
Iteration gives the same moment bound for each fixed-radius size.
Conditioning on a specified present edge is handled by starting
the exploration at both ends.

On a tree, freeze the decisions outside a ball. A boundary vertex
may be blocked by an exterior neighbor. Otherwise it has the option
to enter. Given child gains $B_j$, the gain of allowing their parent,
rather than forbidding it, is
\begin{equation}\label{eq:gain}
 B=\left(w-u_i-\sum_j B_j\right)_+,\qquad (u_L,u_R)=(0,u).
\end{equation}
Indeed, selecting the parent forfeits exactly those gains.
At a boundary vertex use the interval from zero to $(w-u_i)_+$.
Each update reverses order. The two endpoint recursions therefore
bracket the root decision for \emph{every} exterior: test whether
the expression inside the positive part is positive. We call the
decision certified when both bounds agree. Treat non-tree balls as
uncertified. A global optimum has to optimize the interior under its
own exterior. No distribution for that exterior is assumed.

Ties are null at any fixed parameters: one can take a finite union
of nontrivial affine equalities in the weights, over feasible subsets,
boundaries, edge patterns and even possible reference sets used later.
This does not assert absence of ties simultaneously at all prices.

\subsection{The critical recursion}
In either bounding recursion on the limiting tree a positive gain is
exponential of mean one by memorylessness. Write $x_i/e$ for its
positive probability. A child of type $j$ then has
$\E\exp(-B_j)=1-x_j/(2e)$. The Poisson generating function gives the
update
\begin{equation}\label{eq:T}
 T_i(x)=\exp\{1-u_i-(Kx)_i\}.
\end{equation}
At $u=0$ this is also the warning equation
$\rho_i=\exp(-\sum_j c_{ij}\rho_j)$ of~\cite[eq.~(22)]{SK}
with $c_{ij}=eK_{ij}$ and $x=e\rho$. In our weighted problem the
factor $1/2$ comes from the exponential transform above.

\begin{lemma}\label{lem:squeeze}
The two bounds converge to a common vector $x$ solving $T(x)=x$.
On the graph, the fraction selected within group $i$ converges
in probability to $x_i/e$ at every fixed $u\ge0$. The probability
that a uniform vertex is uncertified vanishes as the radius tends
to infinity after the graph-size limit.
\end{lemma}
\begin{proof}
In coordinates $y_i=\sqrt{x_i}$ the absolute derivative row sum of
$y\mapsto\sqrt{T(y^2)}$, with entrywise powers, is at most
\[
 \exp((1-u_i-r)/2)\sum_j K_{ij}y_j
 \le\sqrt{r\exp(1-u_i-r)}\le1,\qquad r=\sum_j K_{ij}y_j^2.
\]
Along the segment between two distinct vectors, either the row is
constant or $r$ is a strictly convex quadratic in the segment
parameter. In the latter case equality can occur only where $r=1$,
at most twice. Integrating shows strict decrease of sup distance
for any two distinct points, without a uniform contraction factor.
Thus neither two distinct fixed points nor a nontrivial two-cycle
can exist. The decreasing map sends the box $[0,e]^2$ into itself.
Updating the lower bound by the old upper bound and conversely gives
nested boxes whose limiting endpoints form a two-cycle, hence agree.
These boxes also bound the actual initial probabilities.

At each fixed depth the two local decisions averaged over a group
converge to their respective tree means: the two-root calculation
makes the variance vanish. Their expected difference in absolute
value is the difference of the upper and lower probabilities.
Increase depth to squeeze the actual frequency and the probability
of disagreement.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:local}]
At zero shift $x=(1,1)$, and the certificate uses no types.
Ignoring types leaves $\Pois(2e)$ offspring at every vertex.
For a uniform root $o$, write $\mathcal B_R(o)$ for its radius-$R$
ball and $D_r(v)$ for failure of the depth-$r$ certificate at $v$.
Double counting ordered pairs at distance at most $R$ gives
\[
 \Pr\{\exists v\in\mathcal B_R(o):D_r(v)\}
 \le \E[|\mathcal B_R(o)|\,\1_{D_r(o)}]
 \le \big(\E|\mathcal B_R(o)|^2\Pr(D_r(o))\big)^{1/2}.
\]
This tends to zero in the stated order. Replacing all decisions in
the ball by certificates with a default value on failure is therefore
accurate jointly. For fixed $r$ it uses only the unlabelled weighted
ball of radius $R+r$, whose limit is common to all $a$.
\end{proof}

\subsection{What remains after cancellation}
\begin{proof}[Proof of Proposition~\ref{prop:field}]
Rather than expand in $u$ with $a$ close to zero, prescribe a decline.
Put $\tau=a/2$, $x_R=1-\delta$ and $x_L=1+h$, for
$0<\delta\le1/4$. The left equation in \eqref{eq:T} determines $h$:
\[
 \log(1+h)+\tau h=(1-\tau)\delta.
\]
It increases with $\delta$ and $0<h\le e^\delta-1\le2\delta$.
The right equation specifies the required weight reduction,
\begin{align}
 u&=-\log(1-\delta)+\tau\delta-(1-\tau)h \notag\\
  &=\underbrace{-\log(1-\delta)-(e^\delta-1)}_{
     \displaystyle\sum_{j\ge3}(1/j-1/j!)\delta^j}
     +e^\delta(1-e^{-\tau(\delta+h)})+\tau(\delta+h).
     \label{eq:positive}
\end{align}
The identity uses $1+h=e^\delta e^{-\tau(\delta+h)}$.
Every term is nonnegative and the first increases strictly from zero.
The linear and quadratic powers in that term cancel. Summing the tail
geometrically and using $1-e^{-x}\le x$ gives
\[
 \delta^3/6+\tau\delta\le u\le\delta^3+10\tau\delta.
\]
Thus this parametrization covers a common interval of small $u$ for
all $a$, with $\delta\asymp z_a(u)$. By Lemma~\ref{lem:squeeze}
at zero and at $u$, the decline on the right divided by the total
number of vertices tends to $\delta/(2e)$. This proves the claim.
\end{proof}

\section{Counting entrants on the same graph}\label{sec:counts}

We now prove Proposition~\ref{prop:collective}. An \emph{entrant}
is a vertex in $I\setminus A$. If a constraint forbids a pair of
entrants, retaining it may lower the rewarded optimum. To obtain
many such pairs we need more than large expected counts. Imagine
that a fair coin assigns \emph{all} entrants to one side. Both
expected counts are large, but their product on every graph is zero.
We perturb four rewards separately to exclude this difficulty at
the parameters where we count pairs. We remove the perturbation
only from the optimal \emph{value}.

\subsection{Restoring cross edges}
Choose $A$ on the original graph first. On the offset graphs of
Section~\ref{sec:cert}, let $U_i,V_i$ count additions and removals
in group $i$. Thus
\[
 N=(U_L,U_R,V_L,V_R),\qquad mQ=\sum_j N_j,\qquad
 mE=\sum_{i=L,R}(V_i-U_i)_+.
\]
For $s>0$, $\lambda\in[1,2]^4$, and a fixed penalty $K_0\ge0$, set
\[
 \Rwd(N)=s\left(\lambda\cdot N-K_0mE\right),\qquad
 \Lambda=2+K_0.
\]
Changing a single membership bit of the candidate or the reference
changes the reward by at most $\Lambda s$. The expression uses
raw counts, so adjoining unchanged vertices has no effect.

Retain each original cross edge with both ends outside $A$
independently with probability $t\in[0,1]$. Keep all other
original edges. Choose $K_0$ as in Lemma~\ref{lem:leaf}.
Let $J$ be an optimizer on the resulting graph and define
\begin{equation}\label{eq:profit}
 Z_m(s,\lambda,t)=\frac1m\max_I
  \{W(I)-W(A)+\Rwd(N(I))\},\qquad P_m=\E Z_m.
\end{equation}
Increasing $t$ restores the missing cross edges. When we count
entrants at these rewards we mean the vertices of $J\setminus A$.
The reference $A$ remains feasible. At $t=1,\lambda=\1$ the maximum
tests all original sets in \eqref{eq:collective}. We will show
\begin{equation}\label{eq:goal}
 Z_m(s,\1,1)\le C s^{5/3}\qquad\text{with high probability}.
\end{equation}
The constant will not depend on $a$.

\subsection{Removing edges can change the old optimum}
In restoration the reference set need not remain optimal without
the reward. On a three-vertex path of weights $2,3,2$ the two
endpoints win, whereas in the triangle the middle wins. Removing
the edge between the two unselected endpoints of the triangle
changes the winner. Nevertheless, on our random graphs,
\begin{equation}\label{eq:baseline}
 0\le P_m\le 2s\,\E Q(J)+o(1)
\end{equation}
uniformly in $t$, for fixed $s$.

To prove it, take an original tree ball and freeze the original
exterior. At a deleted internal edge, parent and child were both
absent from $A$. Since the parent was absent, a positive child gain
would have forced the child in. Its original gain was therefore zero.
In the new graph, the missing edge contributes zero to the parent
regardless of the child's new decision. This zero belongs to the
original interval of possible gains. Stop each branch at its first
deleted edge. Boundary changes are already allowed in the intervals
of Section~\ref{sec:cert}, so induction keeps the new unpriced root
decision within the old bounds for \emph{any} such deletions.
Only uncertified roots can change. The expected fraction of these
tends to zero by Lemma~\ref{lem:squeeze}. By Cauchy--Schwarz and
$\E w_i^2=2$, their expected weight per vertex tends to zero too.
This bounds the possible unpriced improvement. Adding the reward,
at most $2smQ(J)$, proves \eqref{eq:baseline}.

\subsection{From values to counts}
\begin{lemma}\label{lem:counts}
Fix $a\in[0,1]$, $s>0$ and the penalty $K_0$.
From any subsequence of sizes one can extract a subsequence
on which the means $P_m$ converge uniformly in $(\lambda,t)$ to
a Lipschitz function $P$, the same for every fixed pair of offsets.
At each fixed point of the parameter box $Z_m-P_m\to0$ in probability.
For almost every interior $\lambda$ and then almost every $t$,
\begin{equation}\label{eq:counts}
 N(J)/m\longrightarrow (u_L,u_R,v_L,v_R)=\nabla_\lambda P/s
\end{equation}
in probability and in mean along this subsequence, at every fixed
offset. Denote the sum of these limits by $q$.
\end{lemma}

\begin{proof}
\emph{A common limit.}
Changing $\lambda$ changes the normalized value by at most
$s\|\Delta\lambda\|_\infty$. Couple retentions by common uniform marks.
An extra constraint costs at most $w_i+\Lambda s$ in total score
by dropping endpoint $i$. Sum over all present cross pairs
whose retention marks change, without restricting to eligible ones.
Marks are independent and the expected number is $O(m|\Delta t|)$,
so the means are uniformly Lipschitz and nonincreasing in $t$.
Boundedness and compactness give a uniformly convergent subsequence
at zero offsets.

Couple fixed offsets by restricting a common larger graph, keeping
the denominator $n$ in edge probabilities. A fixed-radius ball at
a uniform old vertex meets any of the finitely many new vertices with
probability $o(1)$. Letting the radius increase after $n$, the
certificates imply that the expected fraction of old reference bits
that change vanishes. Compare the two subtracted original maxima
separately: deleting vertices changes their value by at most the sum
of deleted weights. For fixed reference bits, restricting candidates
and extending them by zeros costs at most the deleted weights plus
$\Lambda s$ per deletion in the rewarded maximum.

For clarity, if reference bits used in the reward and edge rules
change on a set $D$, the additional discrepancy in \emph{total}
rewarded maxima is bounded by
\begin{equation}\label{eq:relabel}
 \Lambda s |D|+\sum_{i\in D}\deg_*(i)(w_i+\Lambda s).
\end{equation}
Here $\deg_*$ is degree in the original graph. In either comparison
direction drop a changed endpoint of
each newly forbidden edge. The first term pays for changing reference
bits, the second for repairing feasibility. Cauchy--Schwarz at a
uniform vertex and the bounded second moment of
$\deg_*(i)(w_i+\Lambda s)$ give $o(m)$ in expectation, even for a
dependent $D$. Normalizing by the altered size costs $o(1)$ in mean.
These comparisons transfer the same limit to all fixed offsets.

\emph{Concentration.}
Approximate just the reference bits in the reward and edge rules
by depth-$r$ certificates, setting uncertified bits to zero. Keep
the subtracted original maximum exact. By \eqref{eq:relabel} the
normalized mean absolute error vanishes as $r$ increases after $n$.
For fixed $r$, resample one independent input at a time: a vertex
weight, or all edge and retention variables for a single pair.
Changing a weight by $h$ costs directly at most $2|h|$ in the two
total maxima, and can alter certificates only within radius $r$.
A pair matters only if present before
or after resampling, an event of probability $O(1/n)$. Conditional
on this event, dropping an endpoint bounds the direct changes, and
only certificates near the endpoints can change. The entire cost in
\eqref{eq:relabel} in these balls has bounded second moment at fixed
$r$: enlarge the balls by one to include incident edges, force the
pair present, and use the exploration moment bounds and independent
weight moments. This argument also bounds the cost for a resampled
weight using both its old and new values.

For independent inputs, the variance is at most half the sum of
expected squared changes under independent replacement. This follows
by revealing inputs in order, summing the orthogonal increment
variances and applying conditional Jensen to each replacement.
For the approximate total the bound is $O_r(m+m^2/n)$.
Divide by $m^2$, then remove the approximation and its centering.
This proves the claimed concentration.

\emph{Joint counts.}
The limit is convex in each reward coordinate. The one-sided slopes
are measurable limits of difference quotients. By Fubini, for almost
every interior $\lambda$ and almost every $t$ all four partials exist.
At any such point test the \emph{same} optimizer at the two neighboring
prices. With $e_j$ the $j$th coordinate vector,
\[
 \frac{Z_m(\lambda,t)-Z_m(\lambda-h e_j,t)}h
 \le \frac{sN_j(J)}m\le
 \frac{Z_m(\lambda+h e_j,t)-Z_m(\lambda,t)}h .
\]
For fixed $h$ the bounding slopes converge in probability to their
deterministic counterparts. Let $h\downarrow0$. There are only four
counts, all bounded after normalization, so convergence is joint and
also in mean. Only the common deterministic limit defines the good
parameter points. No pathwise convergence over a continuum is needed.
\end{proof}

\subsection{Why both groups must contribute}
We relate the four counts by adding one leaf. The graph with the
leaf has a different size, which is why Lemma~\ref{lem:counts}
kept the offsets. The next comparison is between averages under
two ordinary product laws, not a conditional law given a successful
change of optimizer.

\begin{lemma}\label{lem:leaf}
At points of \eqref{eq:counts}, for all sufficiently small $s$,
\[
 \min(u_L,u_R)\ge c q-C s.
\]
A single absolute penalty $K_0$ suffices.
\end{lemma}
\begin{proof}
Start at zero offsets. Append a specified right vertex and require
that its sole original neighbor $i$ be on the left. This has probability
\[
 p_{\rm leaf}=|L|p_{\rm out}(1-p_{\rm out})^{|L|-1}
                 (1-p_{\rm in})^{|R|}\longrightarrow e(2-a)e^{-2e}.
\]
The neighbor is uniform on the left and the old instance retains
its product distribution. Assign the leaf weight $1<y<2$ and
translate $w_i$ to $w_i+y+\Delta$. On each neighbor choice this
is injective with unit Jacobian. Relative to the old weight measure
the new density contributes $e^{-2y-\Delta}\,dy$.

Take $\Delta=2\Lambda s\le1$ and start with a priced entrant $i$.
Require that the original best exclusion beat the best inclusion
by more than $\Delta$. The gap restriction costs at most $\Delta$
in unconditional probability: with all other original inputs fixed
the signed advantage of inclusion is $w_i$ minus a threshold and
the density is bounded by one. We did not condition this density
on $i$ being an entrant.

In the original optimization the best exclusion now takes the leaf,
gaining $y$; inclusion gains $y+\Delta$. The gap preserves all old
labels and the leaf is selected. The leaf edge is therefore compulsory,
and all old retention decisions stay in force. In the rewarded problem
every optimal exclusion of $i$ also takes the leaf, since $y>\Lambda s$.
It gains $y$ and no new reward, before subtracting the common baseline.
The old winning inclusion gains $y+\Delta$ and loses at most $\Lambda s$
in reward. It still beats every exclusion. Thus the leaf is removed.

Let $V_R^+$ denote the removal count under the ordinary law with one
extra right vertex. Exchangeability \emph{before} requiring the leaf
event, followed by integration over the constructed subdomain, gives
\[
 \frac{\E V_R^+}{|R|+1}
 \ge p_{\rm leaf}\int_1^2 e^{-2y-\Delta}\,dy\,
           \left(\frac{\E U_L}{|L|}-\Delta\right)_+.
\]
The two unconditioned within-group fractions tend to $2v_R$ and
$2u_L$. Hence $v_R\ge\gamma(u_L-2\Lambda s)$ and likewise
$v_L\ge\gamma(u_R-2\Lambda s)$, where
$\gamma=e^{1-2e}\int_1^2 e^{-2y-1}\,dy>0$ is independent of the penalty.

Nonnegative profit and the unpriced estimate preceding
\eqref{eq:baseline} give $K_0\sum_i(v_i-u_i)_+\le2q$ by count
convergence. Thus $u_L+u_R\ge(1/2-1/K_0)q$.
Choose $K_0\ge\max(8,32/\gamma)$ once and for all. One group has
at least $q/8$ additions in normalized units. The other then has
at least $\gamma q/8-2\gamma\Lambda s-2q/K_0$, as required.
\end{proof}

\section{The cost of forbidding an entrant}\label{sec:trees}

A new edge may rule out the rewarded optimum yet cost almost nothing
if a different set can replace it. For a vertex $i$ let $b_i$ be the
drop in the \emph{total} maximum in \eqref{eq:profit} when $i$ is
forbidden, with the modified graph, reference and reward held fixed.
Call an entrant weak if $b_i\le h$. The following estimate explains
the scale at which conflicts will start to matter.

\begin{lemma}[Weak entrants]\label{lem:weak}
At a point of count convergence in Lemma~\ref{lem:counts},
for $s\le h\le1$,
\begin{equation}\label{eq:weak}
 \limsup_{n\to\infty}\E\frac{\#\{\text{weak entrants}\}}m
 \le C\left(\sqrt{sh}+h\sqrt q\right)
\end{equation}
along the chosen subsequence.
\end{lemma}

A bound of order $h$ from a single weight density would be too
large at $h=s^{1/3}$. We will exploit a second restriction: an entrant
must reverse an original decision. To see how much that can buy, force
one vertex first in and then out of the \emph{unrewarded} optimum.

\subsection{A tree determined by two optima}\label{sec:cut}
Fix a root $o$ of either type. Specify a set $S$ of $k$ vertices
containing $o$ and a tree on $S$ rooted at $o$. Write $H$ for the
induced graph on its complement, and $A_H$ for the original
maximum-weight independent set of $H$. Consider these conditions:
\begin{enumerate}
\item The original graph induced on $S$ is exactly the tree. There is
no original edge from $S$ to $A_H$.
\item Working from the leaves up, every nonroot difference
$z_i=w_i-\sum_{j\text{ child of }i} z_j$ is positive.
\end{enumerate}
Write $T$ for the sum of the differences at the root's children.
There is no condition yet on $w=w_o$. We call this event a tree cut.

Ignoring edges from $S$ to $H$ gives an upper bound on each of
the two conditional optima. Both bounds are attained: take $A_H$
and alternate membership on the tree starting from the prescribed
root bit. Positivity of the $z_i$ forces exactly this pattern by
\eqref{eq:gain}. The difference in weights (root in minus root out)
is $w-T$. In particular the two conditional winners recover $S$ as
their symmetric difference, hence also its induced tree. For this
root the cut events over all specifications are disjoint. Every
internal tree edge survives the deletion step since one end belongs to $A$.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
 on/.style={circle,fill=Ink,draw=Ink,inner sep=0pt,minimum size=5mm},
 off/.style={circle,fill=white,draw=Ink,thick,inner sep=0pt,minimum size=5mm}]
 \foreach \i/\lbl in {0/Root in,1/Root out}{
  \begin{scope}[xshift=\i*6.9cm]
  \node at (1.05,.78){\lbl};
  \node at (4.47,.78){Exterior $H$};
  \draw[Ink,thick] (0,-1)--(1,0)--(2,-1)--(2,-2) (0,-1)--(0,-2);
  \draw[Ink!50] (4,0)--(5,-1)--(4,-2);
  \draw[Ink!65,dotted] (3,.37)--(3,-2.34);
  \draw[very thick,dashed,Rust] (2,-1)--(5,-1);
  \node[on] at (4,0){}; \node[on] at (4,-2){};
  \node[off] at (5,-1){}; \node[right] at (5.34,-1){$j$};
  \ifnum\i=0
   \node[on] at (1,0){}; \node[off] at (0,-1){}; \node[off] at (2,-1){};
   \node[on] at (0,-2){}; \node[on] at (2,-2){};
  \else
   \node[off] at (1,0){}; \node[on] at (0,-1){}; \node[on] at (2,-1){};
   \node[off] at (0,-2){}; \node[off] at (2,-2){};
  \fi
  \node[left] at (.76,0){$o$};
  \end{scope}
 }
\end{tikzpicture}
\caption{The two original optima with the root fixed. Every tree
decision reverses, while the same exterior set $A_H$ (filled) works
on both sides. The dashed edge does not obstruct either optimum.
It can matter after rewarding changes if the exterior now selects
$j$.}\label{fig:cut}
\end{figure}

\subsection{The cut size and the exterior}
For either root type the probability of a size-$k$ cut tends to
\[
 \mu_k=\frac{2e^{-k-1}(k+1)^{k-2}}{(k-1)!},\qquad
 \sum_{k\ge1}\mu_k=1,\qquad \mu_k\asymp k^{-3/2}.
\]
Indeed, these are the unweighted cut probabilities $u_k$ in
\cite[Lemma~3.1]{NC} with the companion's tree parameter equal
to one, followed by Stirling's
formula. The tree event there is precisely the one above. For
every fixed pair of offsets, $m=n+O(1)$, each row sum remains
$2e+O(1/n)$ and the probabilities are at most $5e/m$ for large $n$.
Thus the lemma applies also to these graphs.

We need to use this law \emph{with} a test on the exterior.
Expose $H$ first, before any edges across the cut. If $\sigma(v)$
denotes type, the conditional probability of avoiding $A_H$ is
\begin{equation}\label{eq:density}
 \prod_{v\in S}\prod_{j=L,R}
 (1-4eK_{\sigma(v),j}/n)^{|A_H\cap j|}
 \longrightarrow e^{-2k}
\end{equation}
in $L^1$ for fixed $k$. Indeed $|A_H\cap j|/n\to1/(2e)$ in
probability by Lemma~\ref{lem:squeeze}, each row sums to one and the
product is bounded. Thus we may replace it by $e^{-2k}$ even against
a bounded exterior test varying with $n$. The remaining original
pairs from $S$ to $H\setminus A_H$ are still independent with their
original probabilities. This exposure does not condition on the full
winner.
In particular we can work first with a finite list of sizes $k\le k_*$
and bound everything else by the complementary probability. We let
$n$ tend to infinity before increasing $k_*$. We need no approximation
by trees of size growing with $n$.

\subsection{Two restrictions on the root weight}
\begin{proof}[Proof of Lemma~\ref{lem:weak}]
Take a uniform root. On a cut it can enter only when $w<T$.
Throughout this interval, with the other data fixed, the original
reference, modified graph and reward function do not change.
In the rewarded optimization the best inclusion score minus the
best exclusion score has slope one in $w$. To enter with ban cost
at most $h$ therefore requires an interval of length at most $h$.
We integrate against the original density bounded by one, \emph{not}
the density conditional on losing.

For a second restriction, let $J_H$ optimize the rewarded problem
on $H$ with its own counts and reference $A_H$. Call it a hit if
any original edge runs from $S$ to $J_H\setminus A_H$,
as in Figure~\ref{fig:cut}. In the absence of a hit,
$(A\cap S)\cup J_H$ is feasible since there are also no original
edges from $S$ to $A_H$. Its reward is exactly the outside
reward, since no interior bit changes. A rival including the root
loses at least $T-w$ in interior weight, and its exterior evaluated
alone cannot beat $J_H$. Appending its interior counts can raise
its reward by at most $\Lambda sk$. This last bound uses a change
of at most $k$ bits, not additivity of the deficit penalty.
Thus without a hit we require $T-w\le\Lambda sk$ as well.

Given the exterior and the avoidance condition in \eqref{eq:density},
the hit probability is at most
$\min(1,4ek|J_H\setminus A_H|/n)$ independently of $w$.
Use \eqref{eq:density} and the common count limits at every fixed
offset before summing over types. The limiting upper bound on the
weak fraction is at most
\[
 \sum_{k\ge1}\mu_k
 \big\{\min(h,\Lambda sk)+h\min(1,4ekq)\big\}.
\]
Since $\sum_k\mu_k\min(1,kx)=O(\sqrt x)$ by splitting at $1/x$,
the two terms give \eqref{eq:weak}.
\end{proof}

\section{How much do the restored conflicts cost?}\label{sec:edges}

\subsection{The price of a pair}
Turn a single constraint $ij$ from off to on. In the off state
let $b_i,b_j$ be the two ban costs. The drop in total score is
exactly $\min(b_i,b_j)$: the new feasible family is the union of
the two families forbidding one endpoint. This is the weighted
form of the edge test used in interpolation for independent sets
by Bayati, Gamarnik and Tetali~\cite[proof of Proposition 2]{BGT}.
Here the reference itself was selected using the original graph.
We have to compare in the right direction.

\begin{lemma}\label{lem:derivative}
In restoration, with $p=p_{\rm out}$,
\begin{equation}\label{eq:insert}
 -\partial_t P_m\ \ge\
 \frac{p}{m(1-p)}\,\E
 \sum_{\substack{i\in L\setminus A,\ j\in R\setminus A\\
                  ij\text{ absent originally}}}\min(b_i,b_j).
\end{equation}
\end{lemma}
\begin{proof}
Condition on the original data.
The mean over independent retention variables is a finite polynomial.
Differentiating one coordinate at a time gives a sum over eligible
constraints of their mean drops divided by $m$, with all other
retentions sampled at $t$. The drops are nonnegative and integrable
by the endpoint bound in Lemma~\ref{lem:counts}.

In restoration expose everything in the original instance except the
presence of a specified cross pair. Compute the original winner with
the pair \emph{absent}. Keep only cases in which both endpoints are
outside this winner. Inserting the pair preserves the winner: it is
still feasible, and insertion only removes alternatives. Hence the
other eligibility rules agree, and with the new edge switched off
the two rewarded problems coincide. The derivative counts this
contribution with probability $p$, while the sum on the right sees
it with probability $1-p$. The discarded cases cannot hurt the
lower bound. The reverse argument, deleting a present edge between
unselected vertices, would fail by the triangle example in
Section~\ref{sec:counts}.
\end{proof}

\subsection{Bounding the reward}
Fix $a,s$ and use the subsequence and differentiability points of
Lemma~\ref{lem:counts}. Write $X_L,X_R$ for the numbers of entrants
with ban cost greater than $h=s^{1/3}$. Apart from subtracting $h$
times the number of original edges, the sum in \eqref{eq:insert}
is at least $h X_L X_R$. The subtraction has expectation $O(hm)$
before the factor $p/(m(1-p))$.

Suppose $q\ge M_1 s^{2/3}$, for a large absolute $M_1$.
By Lemmas~\ref{lem:counts} and~\ref{lem:leaf} the two addition counts
are simultaneously at least $cqm$ with probability tending to one,
after shrinking the allowed range of $s$. The limiting upper bound
in \eqref{eq:weak} divided
by $q$ is at most
\[
 C\left(\frac{s^{2/3}}q+\frac{s^{1/3}}{\sqrt q}\right)
 \le C(M_1^{-1}+M_1^{-1/2}).
\]
Choose $M_1$ so large that Markov's inequality leaves probability
at least $1/2$ for the required counts \emph{after} removing weak
entrants to exceed $cqm/2$ for large $m$. This is a lower bound
on an expected number of pairs, not a claim that the weak counts
concentrate. Since $p\ge 1/n$ and $P\le2sq$ by
\eqref{eq:baseline}, we obtain, also in the complementary range of $q$
by enlarging $C$,
\begin{equation}\label{eq:flow}
 \liminf_{n\to\infty}(-\partial_t P_m)
 \ge c s^{1/3}\big(P/s-C s^{2/3}\big)_+^2 .
\end{equation}

For almost every $\lambda$ the bound holds for almost every $t$.
Integrate the nonnegative derivatives over an arbitrary subinterval
of $[0,1]$. Fatou's lemma and convergence of the endpoint values give
the corresponding integrated inequality for $P$. Since $P$ is
Lipschitz, it obeys the differential inequality almost everywhere.
Put $D=C s^{5/3}$. If $P(\lambda,1)>D$, then $P>D$ throughout,
and
\[
 \partial_t\frac1{P-D}
 =\frac{-\partial_t P}{(P-D)^2}\ge c s^{-5/3}.
\]
Integration gives $P(\lambda,1)\le D+c^{-1}s^{5/3}$; otherwise the
bound already holds. Extend to $\lambda=\1$ by continuity of the
value, not of the counts. Every subsequence admits this argument.
It follows that $\limsup_n P_m(s,\1,1)\le C' s^{5/3}$, at each
fixed offset. Concentration with a larger constant proves
\eqref{eq:goal}, and hence \eqref{eq:collective}.

\section{The exact price of moving in one direction}\label{sec:direction}

Now set $a=0$ and take equal groups. A special feature of the
bipartite graph is that every rival splits into two legal changes
of opposite directions. We first price each separately. Then we
must show why buying half the changes in each direction cannot
save a factor of eight.

\subsection{An order on feasible sets}
Encode a set by its membership bits on $L$ and its \emph{absence}
bits on $R$. Write $M(I)$ for the sum of these bits. An edge
requires the left bit to be at most the right bit. Coordinatewise
minimum and maximum, written $\wedge,\vee$, preserve this inequality.
For any legal $I$, put $I_+=I\vee A$ and $I_-=I\wedge A$. Then
\begin{equation}\label{eq:pieces}
 \ell(I)=\ell(I_+)+\ell(I_-),\qquad
 Q(I)=Q(I_+)+Q(I_-).
\end{equation}
Indeed, $W$ is affine in the bits, and sorting assigns each changed
bit to exactly one piece. Both losses are nonnegative. The plus
piece adds only on the left and removes only on the right; the
minus piece reverses these roles. A single within-group edge could
invalidate this argument.

Let $B(t)$ maximize $W+tM$. If $s<t$, replacing the two optimizers
at $s,t$ by their minimum and maximum increases their combined score
by $t-s$ per bit that went down. Thus $B(s)\le B(t)$ in the bit
order. This is the nesting familiar from parametric cuts
\cite[Lemma 9.1]{Hochbaum}. Since $B(0)=A$, for $t\ge0$ we have
\begin{equation}\label{eq:direction}
 D_n(t)=\frac{M(B(t))-M(A)}n=Q(B(t)),\qquad
 G_n(t)=tD_n(t)-\ell(B(t))=\int_0^t D_n(u)\,du .
\end{equation}
The integral follows by subtracting the line for $A$ from the upper
envelope of the finitely many affine scores and dividing by $n$.
Ties at breakpoints do not affect the integral. Every $J\ge A$ obeys
\begin{equation}\label{eq:dual}
 \ell(J)\ge t Q(J)-G_n(t).
\end{equation}
For $J\le A$ use the analogous construction with $-M$ and $B(-t)$.

\subsection{A positive shift needs a correction}
\begin{lemma}\label{lem:response}
At every sufficiently small fixed $t\ge0$, $D_n(t)$ converges in
probability to a deterministic $D(t)$, where
\[
 D(0)=0,\qquad D(t)\sim\kappa t^{1/3}
 \quad(t\downarrow0),\qquad \kappa=12^{1/3}/e.
\]
\end{lemma}
\begin{proof}
The tilted weights are $w+t$ on $L$ and $w-t$ on $R$, up to a
constant in the objective. Use the local bounds of
Section~\ref{sec:cert} on the alternating Poisson tree. A positive
right gain is still exponential; a positive left gain need not be.
Write $y/e$ for the right positive probability. At a left vertex
the sum $S_y$ of right gains has a $\Pois(2y)$ number of independent
$\Exp(1)$ summands. Define
\[
 X_t(y)=2e\big(1-\E\exp(-(w+t-S_y)_+)\big).
\]
This is the quantity needed for the next right update:
the new right parameter is $\exp(1-t-X_t(y))$.

For fixed $v=t-S_y$, the expectation over $w$ of
$1-\exp(-(w+v)_+)$ equals $e^v/2$ if $v\le0$, and
$1-e^{-v}/2$ otherwise. Since $\E e^{-S_y}=e^{-y}$,
\begin{equation}\label{eq:clip}
 X_t(y)=e^{1+t-y}-r_t(y),\qquad
 r_t(y)=2e\,\E[(\cosh(t-S_y)-1)\1_{\{S_y<t\}}].
\end{equation}
The atom at $S_y=0$ makes the correction nonzero for $t>0$.
It is at most $2e(\cosh t-1)=O(t^2)$ and is nonincreasing in $y$
by coupling through extra Poisson summands.

The two-step map $y\mapsto\exp(1-t-X_t(y))$ is a continuous
nondecreasing self-map of $[0,e]$, by the expectation defining $X_t$.
Its fixed points are bounded away from zero for bounded $t$ since
$X_t\le2e$. They solve
\[
 H_t(y)=\log y-1+t+e^{1+t-y}-r_t(y)=0.
\]
At zero $H_0(1)=0$ and $H_0'(y)=1/y-e^{1-y}\ge0$ with equality only
at one. Uniform convergence away from zero forces every root to tend
to one as $t\downarrow0$. With $v=y-1$,
\[
 0=v^3/6+2t+O(v^4+t|v|+t^2).
\]
The error is $o(|v|^3+t)$, so $v=-(12t)^{1/3}(1+o(1))$ at every
root. Between any two putative roots the smooth part has derivative
$v^2/2+O(|v|^3+t)>0$, and $-r_t$ is nondecreasing. Thus there is
only one root for small positive $t$.

The iterates from the endpoints of $[0,e]$ squeeze all others to this
root. For either parity of the tree depth, start at the lowest updated
right layer: its bounding gains are mixtures of zero and exponentials,
with parameters in that interval. The limiting inclusion probabilities
on the two sides are therefore
\[
 P_L(t)=\E\min(1,e^{t-S_y})=e^{t-y}+O(t),\qquad P_R(t)=y/e .
\]
Clipping costs at most $e^t-1$. The two-root argument of
Lemma~\ref{lem:squeeze} applies to the bounding decisions, giving
both empirical frequencies, also at zero on the same graph.
At zero both are $1/e$. By nesting and equal side sizes,
\[
 D(t)=\tfrac12(P_L(t)-P_R(t))=(-v+O(v^2+t))/e .
\]
This proves the claimed normalization.
\end{proof}

\subsection{An attainable upper bound, and a gap}
For fixed small $t$ the bounded responses converge in mean at each
price in $[0,t]$. Integrate the mean absolute error to obtain
$G_n(t)\to G(t)=\int_0^t D(u)\,du$ in mean. Hence, as $t\downarrow0$,
\[
 G(t)\sim \tfrac34\kappa t^{4/3},\qquad
 tD(t)-G(t)\sim\tfrac14\kappa t^{4/3}.
\]
For any fixed $x>0$ take $t=(xd/\kappa)^3$. The distance of $B(t)$
converges to $xd(1+o(1))$ and its original loss to
$\Cstar x^4d^4(1+o(1))$, where
\[
 \Cstar=\frac{1}{4\kappa^3}=\frac{e^3}{48}.
\]
Here the small errors concern $d\downarrow0$ after the graph limit.
Conversely \eqref{eq:dual} at this price implies, with high probability,
\begin{equation}\label{eq:onesided}
 \ell(J)\ge (\Cstar x^4-o(1))d^4
 \quad\text{for every one-direction set with }Q(J)\ge xd ,
\end{equation}
simultaneously for both directions. For each fixed $d$ the error
in replacing either random profit by its limit can be taken below
$d^5$ with high probability. Taking $x=1+\eta$ for fixed $\eta>0$
gives an actual set clearing the integer quota for small enough $d$.
Letting $\eta$ decrease proves the one-direction assertion.

For unrestricted sets we can apply \eqref{eq:dual} to both pieces
at the \emph{same} price $(d/(2\kappa))^3$ and add. This gives only
$(\Cstar/8-o(1))d^4$, consistent with a cost
$2\Cstar(d/2)^4$ for splitting the quota equally. A split is possible:
take two disjoint edges, each joining a project worth 3 to one worth 2.
Put the two winners on opposite sides. Switching both edges changes
two decisions in each direction. An edge between the two losers
would rule out the combined switch but leave each one possible.
We next show that a large cheap split becomes improbable even if
the rival sees every conflict before choosing its two pieces.

\section{Why the two directions cannot both be cheap}\label{sec:mix}

Fix $H>0$ and $0<\eta<1/2$. Call a set cheap if $\ell\le Hd^4$.
We must exclude a cheap set whose two pieces each change at least
$\eta dn$ decisions. The difficulty is that the rival can choose
both pieces after inspecting every edge.

\subsection{What the optimum leaves unexamined}
Reveal $A$, the weights and the presence or absence of every edge
incident to $A$. Call this the record. Conditional on the record,
the edges between $L\setminus A$ and $R\setminus A$ are independent
with probability $p=4e/n$.

To verify this assertion, fix a candidate $A_0$ before revealing
anything. The weights and pairs incident to $A_0$ decide its legality
and whether it wins against all sets comparable to it in the bit
order: each such set adds vertices on only one side. These tests
decide $A=A_0$, since any better rival would give a better comparable
set by sorting with $A_0$ as in \eqref{eq:pieces}. Conditioning on
each possible $A_0$ thus leaves the indicated product law intact.
In particular all directional alternatives, their losses and the
tilted winners $B(\pm t)$ are record-measurable. We make no such
independence claim for the weights.

\subsection{Small pools of possible additions}
Choose a fixed $K>2H/\eta$, put $t=Kd^3$, and form the pools
$P_L=B(t)\setminus A$ and $P_R=B(-t)\setminus A$ in ordinary
membership notation. By Lemma~\ref{lem:response}, the record event
$\mathcal E$ that both sizes are at most $M_0dn$ has high probability
for a constant $M_0$ depending only on $K$.

For the plus piece $J$ of a cheap set, retain only its changes
shared with $B=B(t)$ by taking $J'=J\wedge B$. Optimality of
$B$ against $J\vee B$ gives
\[
 n(\ell(J)-\ell(J'))=W(B)-W(J\vee B)
 \ge t|J\diff J'|.
\]
Thus $J'$ is cheap and discards at most $Hdn/K$ changes. Its
additions are a subset of the previous ones in $P_L$. Use join
with $B(-t)$ for the minus piece. If both pieces were large, both
truncated pieces still change at least $\eta dn/2$ decisions.
There is no edge between their addition sets.

Each truncated piece must add at least $r=c_\eta d^{9/8}n$
vertices for some $c_\eta>0$. To see this, removed vertices not
neighboring any addition can all be put back. Their total weight
is at most $Hd^4n$ by optimality of $A$. With high probability
at most $2d^2n$ weights lie below $d^2$, so at most $(2+H)d^2n$
removals are unnecessary. Also $\sum_v(1+\deg v)^9\le Cn$ with
high probability: on each side separately degrees are independent
binomials of mean $2e$ with bounded eighteenth moments. Hence
for \emph{every} set $U$ of additions, H\"older's inequality gives
\[
 \eta dn/2-(2+H)d^2n
 \le \sum_{v\in U}(1+\deg v)\le (Cn)^{1/9}|U|^{8/9}
\]
whenever $U$ comes from such a piece. This proves the bound.

From the record list the addition sets of all cheap directional
alternatives that add at least $r$ vertices, all in the respective
pool. Except on the preceding events
of vanishing probability, a cheap split requires a pair $U,V$ from
these lists with $U\times V$ containing no edge. We do not condition
the hidden edges on any degree or weight estimate used to obtain
this implication.

\subsection{Count restrictions, not entire sets}
A trace on a sample $S$ is the string of membership bits on $S$.
We need only distinguish sets that differ at the ends of edges
that could block the two moves.

\begin{lemma}\label{lem:trace}
Fix a graph and a sample $S$ before drawing the independent weights.
Let $N(S)$ count the traces of sets with loss at most $b$ per vertex.
For $\beta,\delta>0$,
\[
 \Pr\{\log N(S)>\beta bn+2|S|/\beta+\delta n\}
 \le 4\beta^2/(\delta^2 n).
\]
\end{lemma}
\begin{proof}
For each feasible trace $z$ let $f(z)$ be $\beta$ times the maximum
weight of an extension. Then $\log N(S)\le\beta bn+Y$, where
$Y=\log\sum_z e^{f(z)}-\max_z f(z)$. Use independent logistic
variables $U_i$ with $\Pr(U_i>u)=1/(1+e^u)$. The binary form of
the perturbation bound in~\cite[Corollary 1]{HJ} is
\[
 \log\sum_z e^{f(z)}
 \le \E_U\max_z\left(f(z)+\sum_{i\in S}U_i z_i\right).
\]
For one bit, integrating the logistic tail gives
$\E\max(x,y+U)=\log(e^x+e^y)$, allowing a missing branch.
For more bits, apply induction to the two branches of the first
bit, using common noise on the remaining bits. Jensen's inequality
for the convex two-term log-sum-exp moves the expectation outside;
the one-bit identity finishes the induction. The counting version
for a binary family is already in~\cite[Theorem 3.1(1)]{BS}.

Insert the noises one at a time. Conditional on the other weights
and preceding noises, the two best branch scores at $i$ have the
form $x,y+\beta w_i$, with $x,y$ independent of $w_i$. Hence the
expected increment from the new noise is
$\log(1+\exp(-|y+\beta w_i-x|))$, or zero for a missing branch.
Integrating against a density at most one bounds this by $2/\beta$
using the exponential envelope on the real line. Thus $\E Y\le
2|S|/\beta$. A weight change of size $h$ changes $Y$ by at most
$2\beta |h|$. The independent replacement variance bound and
$\var(w_i)=1$ give $\var(Y)\le4\beta^2 n$. Apply Chebyshev.
\end{proof}

For an independent sample of rate $O(d)$ take $b=Hd^4$,
$\beta=d^{-3/2}$ and $\delta=d^{5/2}$. Since $|S|=O(nd)$ with
high probability, we obtain
\begin{equation}\label{eq:traces}
 \log N(S)=O(nd^{5/2})
\end{equation}
with high probability, with constants allowed to depend on $H$ and
the sampling rate bound. Counting on all vertices instead would
give only $O(nd^2)$. Nor can we apply the lemma directly to a sample
chosen using the weights. Even on an empty graph, a sample containing
every weight below $d^2$ allows arbitrary deletions of those vertices
at loss at most $d^4$ per vertex with high probability: their limiting
fraction is $1-e^{-d^2}<d^2$. This gives order $nd^2$ in the logarithm
even if the sample is padded to $\lceil dn\rceil$.

\subsection{Two independent edge samples}
Given the record, draw a second independent copy of the edges between
the two pools. If the first graph misses some listed rectangle
$U\times V$, choose the first such pair in a fixed ordering using
only that graph and the record. The second graph hits it at least
\[
 h=pr^2/2=2e c_\eta^2 d^{9/4}n
\]
times with probability at least $1/2$ for large $n$, uniformly by
the binomial variance bound. Thus the probability of any miss is
at most twice that of a miss with at least $h$ hits in the second
graph.

Reveal only the union of the two pool graphs. Let $S_L,S_R$ be
its endpoint sets. We claim that on $\mathcal E$, except with
probability tending to zero, each list has at most
$\exp(C_{H,\eta}nd^{5/2})$ distinct traces on its endpoints.
Here a trace of an addition set records only its additions on the
sample. There are two different comparisons:
\begin{enumerate}
\item Given the record, indicators of being a union endpoint on
the left are independent across left vertices. On $\mathcal E$
each has probability at most $2p M_0dn=8eM_0d$. The number
$T_L(S)$ of distinct traces of the left list increases when $S$
grows. Its conditional tail on $S_L$ is therefore dominated by
its tail on a fresh Bernoulli sample $S^*$ of rate $8eM_0d$
on all vertices, for small enough $d$.
\item Integrate over records, taking $S^*$ independent of the
\emph{entire} original instance. For each realization every listed
directional alternative is legal in that instance, regardless of
hidden edges. Its membership trace determines its addition trace
by removing $A$. Thus, for any $u$,
\[
 \Pr(\mathcal E,\ T_L(S_L)>u)
 \le\Pr(\mathcal E,\ T_L(S^*)>u)
 \le\Pr(N(S^*)>u).
\]
Only the last probability uses \eqref{eq:traces}. We never require
an independent sample to contain the actual endpoints.
\end{enumerate}
Repeat on the right and use a union bound. The two endpoint sets
need not be independent.

Conditional on the record and the union, the list traces are fixed.
Each union edge independently belongs only to the second graph
with probability $p(1-p)/(2p-p^2)\le1/2$. A pair of traces determines
all union edges in its rectangle. If there are at least $h$, every
one must belong only to the second graph for a miss in the first.
On the stated trace event the conditional union bound is at most
\[
 \exp(2C_{H,\eta}nd^{5/2})\,2^{-h}=o_n(1),
\]
since $d^{5/2}=o(d^{9/4})$ as $d\downarrow0$. This excludes a cheap
split even for a rival chosen after seeing all edges.

\begin{proof}[Conclusion of Theorem~\ref{thm:sharp}]
Take $H>\Cstar$. Every cheap set clearing the quota now has a
piece at normalized distance at least $(1-\eta)d$ with high
probability. Apply \eqref{eq:onesided} to that piece. Above $Hd^4$
the lower bound is automatic. The tilted set at $x=1+\eta$ gives
the upper bound, so
$\Cstar(1-\eta)^4-o(1)\le F_n(d,0)/d^4\le\Cstar(1+\eta)^4+o(1)$.
Choose $\eta$ for the tolerance, then $d$ small, then let $n\to\infty$.
\end{proof}

\subsection*{Open questions}
What is the leading coefficient at $a=1$? What are the profiles
at the two transition scales? The ordered limits also leave open
the cost of a fixed number of changes.

\subsection*{Authorship}
I directed the research. AI systems contributed substantially
to the proofs, writing, checks and review. No proof relies on computation.

\end{document}